\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A solution to Stiebitz's conjecture on subgraphs of critical graphs},pdfauthor={Jun Yue}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\col}{\varphi}
\title{A solution to Stiebitz's conjecture\\on subgraphs of critical graphs}
\author{Jun Yue}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A graph is $k$-critical if its chromatic number is $k$ and every
proper subgraph is $(k-1)$-colorable.
Stiebitz [\emph{Combinatorica}, 1987] conjectured that for every
integer $k\ge4$ there is a constant $c_k$ such that every nonempty
subgraph $H$ of a $k$-critical graph is contained in a $k$-critical
graph of order at most $c_k|V(H)|$. In this paper, we prove the stronger assertion
that every such $H$ is an induced subgraph of a $k$-critical graph
of order at most $(2k+3)|V(H)|+3k+4$. Moreover, when $H$ is a
proper subgraph of a $k$-critical graph, we obtain a linear bound
in terms of the order of $H$ and the total degree deficit with
respect to prescribed lower bounds on the degrees of its vertices.
\end{abstract}

\noindent{\small\textit{Keywords.} Critical graphs; graph coloring;
induced subgraphs; critical extensions; graph embeddings.\par}
\smallskip
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 05C15; Secondary 05C35.\par}

\section{Introduction}\label{sec:intro}
All graphs are finite and simple. A graph is \emph{nonempty} if it has at least one vertex.
We write $\chi(G)$ for the chromatic number of $G$.
A graph $G$ is \emph{$k$-critical} if $\chi(G)=k$ and every proper
subgraph of $G$ is $(k-1)$-colorable. A \emph{$k$-critical extension}
of a graph $H$ is a $k$-critical graph $G$ containing $H$ as a
subgraph. We call the extension \emph{induced} if $G[V(H)]=H$.
We study the minimum order of a $k$-critical extension of $H$.

Greenwell and Lov\'asz \cite{gl} and, independently, M\"uller
\cite{muller75,muller79} characterized the proper subgraphs of
$k$-critical graphs. For $k\ge4$, a nonempty graph $H$ is a proper
subgraph of a $k$-critical graph if and only if
$H$ is $(k-1)$-colorable and, for every edge $uv\in E(H)$,
there is a proper $(k-1)$-coloring of $H-uv$ in which $u$ and $v$
receive the same color. Moreover, whenever these conditions hold,
$H$ admits an induced $k$-critical extension.

Fix $k\ge4$ and write $n=|V(H)|$ and $m=|E(H)|$.
Toft \cite{toft} showed that every $(k-2)$-colorable graph $H$
has a $k$-critical extension of order at most $2n+O_k(1)$.
For connected $H$ of order at least two, Sachs and Stiebitz
\cite{sachs} obtained an induced $k$-critical extension of order
$O_k(m)$ under the two conditions above. Joining successive
components by paths of length two with new internal vertices
gives a bound of $O_k(n+m)$ in general. Indeed, the added edges
are bridges, and the two coloring conditions are preserved.
These results leave open the case $\chi(H)=k-1$ when the average
degree is unbounded. For example, the disjoint union of $K_{k-1}$
and $K_{t,t}$ satisfies both conditions and has $\Theta(n^2)$
edges as $t\to\infty$.

In 1987 Stiebitz asked whether a linear bound holds in general.
The following conjecture appears as Problem~5.10 in Jensen and
Toft \cite{jt}. For further background on critical graphs, see
Stiebitz, Schweser and Toft \cite{sst}.

\begin{conjecture}[{\cite{stiebitz}}]\label{conj}
For every integer $k\ge4$ there is a constant $c_k>0$ such that
every nonempty subgraph $H$ of a $k$-critical graph has a
$k$-critical extension of order at most $c_k|V(H)|$.
\end{conjecture}

\pagebreak[4]
We prove Conjecture~\ref{conj} for induced extensions with an
explicit coefficient linear in $k$.

\begin{theorem}\label{main}
Let $k\ge4$ be an integer, and let $H$ be a nonempty subgraph
of a $k$-critical graph. Then $H$ has an induced $k$-critical
extension $G$ satisfying
\[
 |V(G)|\le (2k+3)|V(H)|+3k+4.
\]
If $H$ has no isolated vertices, then $G$ can be chosen so that
\[
 |V(G)|\le (2k+3)|V(H)|+k+1.
\]
\end{theorem}

In their construction, Sachs and Stiebitz \cite{sachs} could
prescribe a common lower bound on the degrees of the vertices of
$H$ while giving every vertex outside $H$ degree $k-1$.
We allow the lower bound to vary with the vertex and express the
order bound in terms of the sum of the resulting degree deficits.
We impose no additional degree condition on the vertices outside $H$.

\begin{corollary}\label{degree}
Let $k\ge4$ be an integer, and let $H$ be a nonempty proper
subgraph of a $k$-critical graph. For each $v\in V(H)$, let $a_v$ be a positive
integer, and write $d_H(v)$ for the degree of $v$ in $H$. Put
\[
 D=\sum_{v\in V(H)}\max\{0,a_v-d_H(v)\}.
\]
Then $H$ has an induced $k$-critical extension $G$ satisfying
$d_G(v)\ge a_v$ for every $v\in V(H)$ and
\[
 |V(G)|\le (2k+3)(|V(H)|+D)+k+1.
\]
\end{corollary}

The key to the linear bound is to encode adjacency in $H$ by
edges between two copies of $V(H)$. With only $O(k)$ new vertices
per vertex of $H$, we construct a graph $F$ containing $H$ in
which $\chi(F-e)<\chi(F)$ for every $e\in E(H)$.

The remainder of this paper is organized as follows.
In Section~\ref{sec:color} we give two elementary coloring
constructions. In Section~\ref{sec:proof} we use them to prove
Theorem~\ref{main} and Corollary~\ref{degree}.

\section{Two coloring constructions}\label{sec:color}
Fix an integer $r\ge3$. Throughout, an $r$-coloring of a graph
$G$ is a proper coloring $\col:V(G)\to[r]$, where $[r]=\{1,\ldots,r\}$.
Let $P$ be an $r$-clique with vertex set $\{a_1,\ldots,a_r\}$.
An $r$-coloring $\col$ of a graph containing $P$ is
\emph{normalized} if $\col(a_i)=i$ for every $i\in[r]$.
Since the vertices of $P$ receive distinct colors, a permutation
of the colors normalizes any $r$-coloring.

For a graph $G$ containing $P$ and a vertex $w\in V(G)\setminus V(P)$,
let
\[
 L(w)=\{i\in[r]:wa_i\notin E(G)\}.
\]
Thus $L(w)$ is the set of colors available at $w$ after $P$ alone
has been colored by $\col(a_i)=i$. To prescribe $L(w)$ for a new
vertex $w$, we join $w$ to $a_i$ precisely when $i\notin L(w)$.
Unless otherwise specified, $L(w)=[r]$. Each construction adds
only the specified edges and uses a distinct set of new vertices.

Let $b\in\{2,3\}$ and let $d$ be the other element of $\{2,3\}$.
We call a vertex $s$ with $L(s)=\{1,b\}$ a \emph{selector}.
In a normalized coloring, $s$ is \emph{selected} if $\col(s)=1$.
The first construction forces a vertex to receive color~$1$
when its selector is selected.

\begin{lemma}\label{force}
Let $G$ be a graph containing $P$, and let $s,v\in V(G)\setminus V(P)$
be distinct vertices with $L(s)=\{1,b\}$ and $L(v)=[r]$.
There is a graph $F$ obtained from $G$ by adding $r$ vertices
and edges incident with them such that a normalized $r$-coloring
$\col$ of $G$ extends to $F$ if and only if
\[
 \col(s)=1\quad\Longrightarrow\quad\col(v)=1.
\]
\end{lemma}
\begin{proof}
For each $c\in[r]\setminus\{1,b\}$ add a common neighbor $p_c$
of $s$ and $v$ with $L(p_c)=\{1,c\}$. To exclude color $b$ at
$v$ when $s$ is selected, add a path $s\,p\,q\,v$ with
$L(p)=\{1,d\}$ and $L(q)=\{d,b\}$.
The $r-2$ vertices $p_c$ together with $p$ and $q$ account
for the $r$ new vertices.

Let $\col$ be a normalized $r$-coloring of $G$. Suppose first that
$\col(s)=1$. In any extension, each $p_c$ must receive color $c$,
while $p$ and $q$ must receive colors $d$ and $b$, respectively.
The new neighbors of $v$ therefore receive precisely the colors
in $[r]\setminus\{1\}$. These forced choices give an extension
if and only if $\col(v)=1$.

If $\col(s)=b$, give $p$ color~$1$ and choose a color for $q$
from $\{d,b\}\setminus\{\col(v)\}$. For each $c\in[r]\setminus\{1,b\}$,
choose a color for $p_c$ from $\{1,c\}\setminus\{\col(v)\}$.
All these sets are nonempty. Since $b\notin\{1,c\}$ and the
vertices $p_c$ are pairwise nonadjacent, these choices work for every $\col(v)$.
\end{proof}

We next force at least one selector to receive color~$1$ while
preserving every coloring in which exactly one does.

\begin{lemma}\label{odd}
Let $G$ be a graph containing $P$, and let $s_1,\ldots,s_N$
be distinct selectors with $N\ge2$ and $L(s_i)=\{1,b\}$ for
each $i\in[N]$. By adding an odd cycle of order at most $N+1$
and edges from the cycle to the selectors and to $P$, we can
obtain a graph $F$ with the following properties.
\begin{enumerate}
\item[\normalfont (i)] In every normalized $r$-coloring of $F$, at least
one of $s_1,\ldots,s_N$ receives color~$1$.
\item[\normalfont (ii)] Every normalized $r$-coloring of $G$ in which
exactly one of $s_1,\ldots,s_N$ receives color~$1$ extends to $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\ell$ be the least odd integer with $\ell\ge N$, and add a
cycle $C=w_1w_2\cdots w_\ell w_1$ on new vertices. For each $i\in[N]$, join
$w_i$ to $s_i$ and put $L(w_i)=\{1,b,d\}$. If $\ell=N+1$,
put $L(w_\ell)=\{1,d\}$.

If all $s_i$ received color $b$ in a normalized $r$-coloring of
$F$, then $C$ would be colored with just $1$ and $d$, which is
impossible for an odd cycle. This proves \textup{(i)}.

For \textup{(ii)}, let $\col$ be a normalized $r$-coloring of $G$
in which $s_j$ is the only selected vertex among $s_1,\ldots,s_N$.
Give $w_j$ color $b$. Every vertex of $C-w_j$ can receive either
$1$ or $d$, so coloring this path alternately with these two colors
completes the extension.
\end{proof}

\section{Proofs of the main results}\label{sec:proof}
Both Theorem~\ref{main} and Corollary~\ref{degree} follow from
the next lemma. The assumption that the prescribed graph $J$ has no isolated vertices
ensures that any subgraph containing all the edges of $J$ also
contains all its vertices. This will allow us to retain $J$ when
we pass to a critical subgraph.

\begin{lemma}\label{core}
Let $r\ge3$ be an integer, and let $J$ be a nonempty graph of order $N$ without
isolated vertices. Suppose that for every edge $uv\in E(J)$
there is an $r$-coloring of $J-uv$ in which $u$ and $v$ receive
the same color. Then $J$ has an induced $(r+1)$-critical extension
of order at most $(2r+5)N+r+2$.
\end{lemma}

\begin{proof}
Take the disjoint union of $J$ and an $r$-clique $P$ as in
Section~\ref{sec:color}. For each $v\in V(J)$, add two selectors
$x_v$ and $y_v$ with
\[
 L(x_v)=\{1,2\},\qquad L(y_v)=\{1,3\}.
\]
Write $X=\{x_v:v\in V(J)\}$ and $Y=\{y_v:v\in V(J)\}$.
Complete the construction of $B$ by adding edges between $X$
and $Y$ according to the rule
\begin{equation}\label{cross}
 x_uy_v\in E(B)\quad\Longleftrightarrow\quad
 u=v\ \text{or}\ uv\notin E(J),\qquad u,v\in V(J).
\end{equation}

Since $J$ is nonempty and has no isolated vertices, $N\ge2$.
Starting with $B$, apply Lemma~\ref{force} to $(x_v,v)$ and
$(y_v,v)$ for each $v\in V(J)$, with $b=2$ and $b=3$, respectively.
Apply Lemma~\ref{odd} to $X$ and $Y$, using $b=2$ for $X$ and
$b=3$ for $Y$. Denote the resulting cycles by $C_X$ and $C_Y$,
respectively, and the resulting graph by $F$.
All applications use the same clique $P$. Since each added edge
has a new endpoint, $F[V(B)]=B$ and hence $F[V(J)]=J$.
Figure~\ref{fig} illustrates the construction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
dot/.style={circle,fill,inner sep=1.8pt}, chosen/.style={circle,draw,very thick,inner sep=3.6pt}]
\foreach \h/\name in {0/u,1/v,2/w}{
 \node[dot,label=above:$x_{\name}$] (x\h) at (0,-1.18*\h) {};
 \node[dot,label=above:$y_{\name}$] (y\h) at (4,-1.18*\h) {};
 \node[dot] (a\h) at ({-2+0.69*abs(\h-1)},-1.18*\h) {};
 \node[dot] (b\h) at ({6-0.69*abs(\h-1)},-1.18*\h) {};
 \draw (a\h)--(x\h) (b\h)--(y\h) (x\h)--(y\h);
}
\draw (a0)--(a1)--(a2)--cycle (b0)--(b1)--(b2)--cycle
(x0) to[bend left=14] (y2) (x2)--(y0);
\node[chosen] at (x0) {}; \node[chosen] at (y1) {};
\node at (-1.6,.8) {$C_X$}; \node at (5.6,.8) {$C_Y$};
\node at (0,.8) {$X$}; \node at (4,.8) {$Y$};
\foreach \h/\name in {0/u,1/v,2/w}{
 \node[dot,label=left:$\name$] (j\h) at (-4.3,-1.18*\h) {};
}
\draw[very thick] (j0)--(j1); \draw (j1)--(j2);
\node at (-4.3,.8) {$J$};
\node[font=\footnotesize] at (1.95,-2.86) {$x_u,\ y_v$ selected};
\end{tikzpicture}
\caption{The construction for the path $J=uvw$. The circles mark
the selectors chosen in the coloring of $F-uv$ below.
The clique $P$ and the paths of Lemma~\ref{force} are omitted.}\label{fig}
\end{figure}

Suppose that $F$ admits an $r$-coloring $\col$, which we may
assume is normalized. By Lemma~\ref{odd}\textup{(i)}, there are
vertices $x_u\in X$ and $y_v\in Y$ of color~$1$. They are
nonadjacent, so~\eqref{cross} gives $u\ne v$ and $uv\in E(J)$.
Yet Lemma~\ref{force} gives $\col(u)=\col(v)=1$, a contradiction.

Now fix $e=uv\in E(J)$. By hypothesis, $J-e$ has an $r$-coloring
$\col$ with $\col(u)=\col(v)$. Permute the colors so that this
common color is $1$. Set $\col(a_i)=i$ for $i\in[r]$ and put
\[
 \col(x_u)=\col(y_v)=1,\qquad
 \col(x_w)=2\ (w\ne u),\qquad \col(y_w)=3\ (w\ne v).
\]
The only pair of vertices in $X\times Y$ receiving the same color
is $(x_u,y_v)$. Since $uv\in E(J)$, we have $x_uy_v\notin E(B)$
by~\eqref{cross}. Deleting $e$ leaves all edges between $X$ and $Y$
unchanged, so $\col$ is a normalized $r$-coloring of $B-e$.

The same constructions applied to $B-e$ give $F-e$.
Only $x_u$ and $y_v$ are selected, and $\col(u)=\col(v)=1$.
Thus Lemma~\ref{force} allows us to extend $\col$ at each of the
first $2N$ steps. As each of $X$ and $Y$ contains exactly one
selected vertex, Lemma~\ref{odd}\textup{(ii)} extends the coloring
over $C_X$ and $C_Y$. Hence $F-e$ is $r$-colorable for every
$e\in E(J)$.

Let $G$ be an inclusion-minimal subgraph of $F$ that is not
$r$-colorable. For any $z\in V(G)$, an $r$-coloring of $G-z$
extends to an $(r+1)$-coloring of $G$ by giving $z$ a new color.
It follows that $\chi(G)=r+1$. By minimality, every proper
subgraph of $G$ is $r$-colorable, so $G$ is $(r+1)$-critical.

As in M\"uller's proof of Theorem~2 in \cite{muller79}, every
edge of $J$ must belong to $G$. Indeed, if $G$ omitted an edge
$e$ of $J$, then $G$ would be a subgraph of the $r$-colorable
graph $F-e$. Since $J$ has no isolated vertices, $G$ also contains
every vertex of $J$. Hence $J\subseteq G[V(J)]\subseteq F[V(J)]=J$.

In addition to $J$ and $P$, the graph $F$ has $2N$ selectors,
$2rN$ vertices from Lemma~\ref{force} and at most $2(N+1)$
vertices on $C_X$ and $C_Y$. Thus
\[
 |V(G)|\le |V(F)|\le N+r+2N+2rN+2(N+1)=(2r+5)N+r+2.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $r=k-1$ and $n=|V(H)|$. If $H$ is $k$-critical, take $G=H$.
Otherwise, let $K$ be a $k$-critical graph containing $H$ as a
proper subgraph. Then $H$ is $r$-colorable. For each $uv\in E(H)$,
criticality gives an $r$-coloring of $K-uv$. The vertices $u$
and $v$ receive the same color, since otherwise this would be an
$r$-coloring of $K$. Restricting the coloring to $H-uv$ verifies
the edge-deletion condition of Lemma~\ref{core}. If $H$ has no
isolated vertices, the lemma gives the bound $(2k+3)n+k+1$.

Suppose now that the set $I$ of isolated vertices of $H$ is
nonempty. Obtain $J$ from $H$ by adding a vertex $w$ with
$N_J(w)=I$. For $e\in E(H)$, take the coloring of $H-e$ above,
recolor all vertices of $I$ with color~$1$ and give $w$ color~$2$.
Neither end of $e$ lies in $I$, so this gives an $r$-coloring
of $J-e$ in which the ends of $e$ retain their common color.
For $v\in I$, start with an $r$-coloring of $H$, give $w$ and $v$
color~$1$ and give every vertex of $I\setminus\{v\}$ color~$2$.
This colors $J-wv$ as required, even if $H$ is edgeless.

The graph $J$ has no isolated vertices and $J[V(H)]=H$.
Lemma~\ref{core} therefore gives an induced $k$-critical
extension $G$ of $H$ with
\[
 |V(G)|\le (2k+3)(n+1)+k+1=(2k+3)n+3k+4.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{degree}]
Let $r=k-1$. For each $v\in V(H)$, attach
$t_v=\max\{0,a_v-d_H(v)\}$ new leaves to $v$. The resulting graph
$J$ has order $|V(H)|+D$ and contains $H$ as an induced subgraph.
Since $d_J(v)=d_H(v)+t_v\ge a_v\ge1$ for every $v\in V(H)$,
$J$ has no isolated vertices.

For $uv\in E(H)$, take an $r$-coloring of $H-uv$ in which $u$ and
$v$ receive the same color, as in the proof of Theorem~\ref{main}.
Give each new leaf a color different from that of its neighbor.
For a new edge $vw$ with leaf $w$, take an $r$-coloring of $H$,
give $w$ the color of $v$ and color the other leaves as before.
Thus $J$ satisfies the hypotheses of Lemma~\ref{core}. The lemma
gives an induced $k$-critical extension $G$ of $J$ of order at most
$(2k+3)(|V(H)|+D)+k+1$. In particular, $G[V(H)]=H$ and
$d_G(v)\ge d_J(v)\ge a_v$ for every $v\in V(H)$.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used a large language model during the preparation
of this manuscript to assist with mathematical exploration,
the checking of arguments, organization and language editing.
The author is responsible for the mathematical statements,
proofs, references and final text.

\bigskip
\noindent Jun Yue\\
School of Mathematical Sciences, Tiangong University\\
Tianjin 300387, P.R. China\\
Email address: \texttt{yuejun06@126.com}
\end{document}